\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Sharp mean size under an internal shadow condition for union-closed families},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={union-closed families, Reimer, mean set size, stability, edge isoperimetry, Lean 4}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rev}{4fd0be198367ab9967e4a54857db47d90385063d2a44c6ce5d3e5b8304215ddc}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}

\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\newcommand{\ep}{\varnothing}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\C}{\mathcal C}
\newcommand{\starc}{C_*}
\newcommand{\Ex}{\mathbb E}

\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries Sharp mean size under an internal shadow\\[3pt]condition for union-closed families}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 29 December 2026\\[2pt]
{\small Southwest Petroleum University \hfill
\href{https://orcid.org/0009-0009-0442-9959}{ORCID 0009-0009-0442-9959}}\par\medskip
\hrule\medskip
\noindent\textbf{Abstract.}
In each nonempty subset of the ground set, suppose that some coordinate
has the following property. Among all subsets there, fewer than one sixth
contain a row of the family that includes this coordinate.
For union-closed families with $m\ge10$ members satisfying this condition,
we determine the infimum of the mean set size minus $\frac12\log_2 m$.
It is $14/15+\frac12\log_2(16/5)$, is never attained and is independent
of any further lower cutoff on $m$. Near the infimum, a deficit bound locates a
subcube through the origin containing almost all the members at density
close to $5/16$. The possible limiting ambient densities at the infimum are
zero and $5/(16\cdot2^k)$ for integers $k\ge0$. The proof uses information
on the first two levels of the generator classes across successive
coordinate deletions. We give the reduction to finite rational
certificates and distinguish it from the formalized part of the proof.

\medskip
\noindent{\small\textbf{Status.} Primarily AI-generated with OpenAI Codex.
Human understanding and verification are partial. This preprint has had
no independent human peer review. See Section~\ref{checks}.}
\par\medskip\hrule
\section{The extremal problem}
Let $P\subseteq2^S$ be a family of distinct sets, called rows,
on a finite ground. We allow unused points. Write
\[
 s=|S|,\quad M=2^s,\quad m=|P|,\quad w=\sum_{X\in P}|X|,\quad
 G(P)=\frac wm-\frac12\log m \quad(m>0).
\]
All logarithms are binary unless denoted by $\ln$, and terminating
decimals in inequalities are exact. Union closure means that $X\cup Y$
belongs to $P$ whenever $X,Y\in P$. Reimer's theorem~\cite{reimer}
gives $G(P)\ge0$ for such families. To measure how far above this
bound one must be under a local restriction, put
\[
 U_i(P,V)=\{Y\subseteq V:\exists X\in P,\ i\in X\subseteq Y\}.
\]
We study the \emph{internal shadow condition}
\begin{equation}\label{condition}
 6\min_{i\in V}|U_i(P,V)|<2^{|V|}
 \qquad (\ep\ne V\subseteq S).
\end{equation}
The rows that contribute on $V$ lie entirely in $V$.
\begin{theorem}[Sharp gap]\label{sharp}
For every union-closed $P$ satisfying~\eqref{condition} with $m\ge10$,
\[
 G(P)>g_*:=\frac{14}{15}+\frac12\log(16/5)\approx1.77236928589 .
\]
For any integer $m_0\ge10$ the infimum over such families with
$m\ge m_0$, on all finite grounds, is $g_*$. The bound fails at nine rows.
\end{theorem}

\begin{theorem}[Concentration]\label{stability}
Under the same hypotheses, there is a $V\subseteq S$ such that,
writing $m_V=|P\cap2^V|$,
\begin{equation}\label{budget}
 m-m_V+\left|m_V-\tfrac5{16}2^{|V|}\right|
 <12000m\big(G(P)-g_*\big).
\end{equation}
\end{theorem}
The first term counts rows to delete. The second controls the density
on the remaining ground. We make no assertion about the uniqueness
of the pattern of rows there or the optimality of the coefficient.

\begin{theorem}[Limiting densities]\label{limits}
Along sequences of union-closed families satisfying~\eqref{condition}
with $m\to\infty$ and $G(P)\to g_*$, the possible limits of $m/M$ are
\[
 \{0\}\ \cup\ \{5/(16\cdot 2^k): k=0,1,2,\ldots\}.
\]
Every limit occurs even with $S\in P$ and $\ep\notin P$.
\end{theorem}

\paragraph{Context.}
Frankl's conjecture asks whether every finite union-closed family with
a nonempty member has a point in at least half its members
\cite{survey}. Condition~\eqref{condition} is necessary for strict failure,
as proved in Appendix~\ref{transfer}. It admits many families with
abundant points, including the sharp examples here. Thus our
infimum describes the strength of this particular necessary condition.
The companion paper~\cite{weighted} uses actual column frequencies
in addition to this condition to obtain a mean size criterion with
constant $15/8$. The general conjecture remains open.

Falgas-Ravry~\cite{fr} studies weight under separation of the ground
points, meaning each pair is distinguished by some row.
Balla, Bollob\'as and Eccles~\cite{bbe} study minimum total size at fixed
cardinality in a prescribed cube. In our problem the dimension varies
and the restriction concerns shadows on every subground.
The earlier manuscript~\cite{earlier} proves a gap above $8/5$ starting
at five rows, and an infimum $1+\frac12\log 3$ for increasing families
under~\eqref{condition}. Here we allow arbitrary union-closed families
and impose the cutoff ten. We build on the generator and ordering
arguments of Aguilera~\cite{ag} and Long~\cite{long}.

\paragraph{Proof strategy.}
Write $J(t)=t\log t$, $J(0)=0$, and put
\[
 E(P)=2w-J(m),\qquad \starc=2g_*,\qquad D(P)=E(P)-\starc m.
\]
We will prove both lower bounds by induction for the same defect $D$.
A set of affine estimates suffices when the reciprocal density
$R=M/m$ is at most $7.8$. The comparison is tight at precisely two
values, $3.2$ and $6.4$. The latter corresponds to discarding one
coordinate and retaining almost every row. To see this we must
distinguish classes of size two from larger classes in the lower face.
At larger $R$, removing a coordinate increases the available margin
per discarded row when one passes back to the original family.
This leads to a bound on the total number of discarded rows, regardless
of how many coordinates were removed. We present the finite certificates
for local estimates in the appendices, separating the analytical
reduction from the arithmetic.

\section{Transferring small classes between faces}\label{faces}
Throughout the proof $P$ is union-closed and satisfies~\eqref{condition}.
We allow small and empty faces, using $R$ only when $m>0$.
For a family $F$ on an $n$-point ground, put $N=2^n$ and define
\[
 p_F=|F|/N,\qquad h_F=|{\uparrow}F|/N,\qquad
 S_F(u)=\frac{(n+u)|F|-2w(F)}N .
\]
Here $\uparrow F$ comprises the points containing some row of $F$.
Choose $i$ minimizing $|U_i(P,S)|$. On $V=S\setminus\{i\}$ take
\[
 A=P\cap2^V,\qquad B=\{Y\subseteq V:Y\cup\{i\}\in P\}.
\]
In this split $n=s-1$, $a=|A|$, $b=|B|$, $m=a+b$ and
$w=w(A)+w(B)+b$. Consequently
\begin{equation}\label{scores}
 2S_P(L)=S_A(L+1)+S_B(L-1),\qquad
 E(P)/m=\log R+L-RS_P(L).
\end{equation}
The lower face inherits union closure and~\eqref{condition}.
For families on a common cube, write $A\vee B$ for all unions of a row
from each. Call a pair $(A,B)$ \emph{eligible} when $B$ is union-closed,
$A\vee B\subseteq B$ and
\begin{equation}\label{controls}
 h_B\le1/3,\qquad 2|U_j(A\cup B,V)|\ge Nh_B\quad(j\in V).
\end{equation}
The minimum split is eligible. Indeed $|U_i(P,S)|=Nh_B$ and
projecting $U_j(P,S)$ into $V$ identifies at most two points.

\begin{lemma}\label{image}
For any families $A,B$ on $V$ one has
$|A\vee B|\ge|A|h_B$. In particular $ah_B\le b$ for an eligible pair.
\end{lemma}
\begin{proof}
Put $C=A\vee B$ and induct on $n$, starting with the trivial
zero-dimensional case. Split each family at any coordinate. Then
$(A_0\cap A_1)\vee B_0\subseteq C_0\cap C_1$ and
$(A_0\cup A_1)\vee(B_0\cup B_1)\subseteq C_0\cup C_1$.
Write $u,v$ for the two displayed intersection and union sizes of
the $A$-faces and $r,t$ for the sizes of the up-closures of $B_0$
and $B_0\cup B_1$. These last families after taking up-closures are
the faces of $\uparrow B$. Adding the induction bounds gives
$2^{n-1}|C|\ge ur+vt\ge(u+v)(r+t)/2$, as $v\ge u$ and $t\ge r$.
\end{proof}

For $X$ in the cube let $[X]_F$ be the class of all points containing
exactly the same $F$-rows as $X$. On $\uparrow F$ with $F$ union-closed
this means having the same largest contained row. Put
\[
 T_k(F)=\{X\in{\uparrow}F:|[X]_F|\le k\},\qquad
 t_k(F)=|T_k(F)|/N,\qquad x_F=t_1(F).
\]
For union-closed $F$, $T_1(F)$ consists of the rows with every superset
in $F$. Indeed a singleton class must consist of its largest contained
row. Any row lacking a superset lacks some immediate superset by union
closure. Such a missing neighbour is in the same class, since any new
subrow would force the neighbour by union.

\begin{lemma}\label{classes}
For every positive integer $k$, an eligible pair satisfies
\[
 T_k(A)\vee B\subseteq T_k(B),\qquad t_k(A)h_B\le t_k(B).
\]
For the two faces of $P$ we also have
$2t_{2k}(P)\ge t_k(A)+t_{2k}(B)$.
\end{lemma}
\begin{proof}
Fix $X\in T_k(A)$ and $Y\in B$. Every $W\in[X\cup Y]_B$
contains $Y$. Deleting $Y\setminus X$ therefore gives an injection.
For $Z\in A$, the row $Z\cup Y$ belongs to $B$, whence
$Z\subseteq W$ if and only if $Z\subseteq X\cup Y$.
Requiring $Z$ to avoid $Y\setminus X$ now puts the image in $[X]_A$.
This proves the inclusion, and Lemma~\ref{image} gives the product.
For a lower point its $P$-class projects into its $A$-class with
multiplicity at most two. Above $X\in{\uparrow}B$, only upper points
are in the class and projection into $[X]_B$ is injective.
The resulting contributions are disjoint.
\end{proof}

Let $h=h_B$, $y=x_B$. Each nonsingleton class has at least two points,
so $2p_B\le h+y$. The lower face of $T_1(P)$ is
$T_1(A)\cap{\uparrow}B$ by stability under unions. It contains
$T_1(A)\vee B$. The upper face is $T_1(B)$. Hence
\begin{equation}\label{cross}
 y\ge hx_A,\qquad 2x_P\ge hx_A+y,\qquad 2p_B\le h+y .
\end{equation}
For $s\ge3$ we obtain
\begin{equation}\label{inside}
 p_P\le1/3,\qquad 2p_P-x_P\le7/15 .
\end{equation}
Indeed every nonempty row has size at least three by~\eqref{condition},
so the assertion holds at $s=3$. Induct using $p_B\le h\le1/3$ and
\[
 2p_P-x_P\le p_A+h(1-x_A)/2
 \le 2p_A/3+(2p_A-x_A)/6+1/6\le7/15 .
\]

\section{Local estimates and small families}\label{local}
The appendices prove the following bounds, including the reduction
to finite calculations. Each rule name refers to a table row.
\begin{lemma}[Local bounds]\label{charts}
For any eligible pair and each row of Appendix~\ref{tables},
\begin{equation}\label{test}
 l\le h_B\le r,\quad x_B\ge\alpha h_B,\quad
 t_2(B)\ge\eta h_B,\quad x_B\le v
 \quad\Longrightarrow\quad S_B(u)\le c .
\end{equation}
Moreover, writing $y=x_B$ and $h=h_B$,
\begin{align}
 S_B(3)&\le h, &
 S_B(2)&\le (h+y-\phi(y))/2,\label{single}\\
 S_B(u)&\le (u-1)h/2+(u-3)y/2-\max(0,\min(y/2,1/4-y))
 &&(u\ge2).\label{extra}
\end{align}
Here $\phi(z)$ denotes the least edge boundary divided by cube size
at dyadic density $z$. It satisfies
$\phi(z)\ge\min(4z,z+1/4)$ for $0\le z\le1/3$.
\end{lemma}
For $y\ge1/9$,~\eqref{extra} gives $S_B(2.2)\le.1$ on splitting
at $1/6$ and $1/4$. Below $1/9$, combining Q2 and Q9y with weights
$.2,.8$ gives $.0994$. Hence
\begin{equation}\label{tenth}
 S_B(2.2)\le.1,\qquad S_B(2.1)\le.087625,\qquad S_B(2)\le.07525
\end{equation}
by interpolation with A18. At $y\ge.115$, the same split
in~\eqref{extra} gives $S_B(2.17)\le73/800$. Thus the upper tests
on $y$ may be dropped for D17 and D17a. The lower tests on $h$ in
B17n and B40n may also be dropped, by Lemma~\ref{cost} below.

\subsection{The first counts}
There are at most $d-2$ triples on any $d\ge2$ points. A witness
to~\eqref{condition} lies in at most one triple there, since two would
give shadow density at least $2/8-1/16>1/6$. Remove that witness
and repeat. For support $W=\bigcup P$ of size $d\ge4$, union closure
gives $W\in P$. With $t$ triples,
\[
 w+6-4m=d-2-t+4\ind_{\ep\notin P}
   +\sum_{X\in P\setminus\{W\}}(|X|-4)_+ ,
 \qquad u_+=\max(u,0).
\]
Thus $w\ge4m-6$, also true on smaller supports. Equality for $d\ge6$
would require $d-2$ triples and no proper row of size above four.
Among three triples, two pairs sharing a triple have unions both full
or both proper. In the first case both partners must equal the
complement of the common triple, impossible. In the second their two
unions have size four and together cover at most five points.
Their union is proper, hence has size at most four, contrary to the
triple bound.

The maximum row counts through dimensions $3,4,5,6$ are bounded by
$2,4,9,19$ respectively, using $b\le\lfloor 2^{s-1}/3\rfloor$ at each
split. Thus $w\ge4m-5$ for $m\ge10$. On five points,
$32S_P(4)\le12+m\le21$. Moreover at nine rows the full row must
occur, and at least five rows have size at least four. All these
belong to $T_1(P)$. In dimension six,
\[
 9m-2w=32(S_A(4)+S_B(2))\le22 .
\]
Indeed if $a\le8$ use $32S_A(4)\le20$ and $32(.07525)<3$.
If $a=9$, then $x_A\ge5/32$ allows A20 by~\eqref{cross}, so
$32S_B(2)\le32(.06)<2$. In both cases use integrality.
Consequently in dimension six the respective lower bounds for $w$
when $m=10,\ldots,19$ are
\begin{equation}\label{counts}
 35,\ 39,\ 43,\ 48,\ 52,\ 57,\ 61,\ 66,\ 70,\ 75 .
\end{equation}
The first three apply in every dimension. For each entry
$2^{400w}\ge m^{200m}2^{709m}$, so $E(P)\ge(709/200)m$.

For the nine-row obstruction take on $12345$ the rows
\[
 \ep,\quad345,\quad245,\quad145,\quad2345,\quad1345,\quad
 1245,\quad1235,\quad12345 .
\]
Unions of distinct triples are listed quadruples and all other unions
are immediate. Deleting $1,2,3$ in turn, keeping only rows on the
remaining ground after each deletion, gives shadows of sizes $5,2,1$
in cubes of sizes $32,16,8$. Then only the empty row remains.
For any subground use the first deleted point belonging to it.
Restricting an increasing shadow by fixing other bits to zero cannot
raise its density, proving~\eqref{condition}. Here $w=30$ and
$G=10/3-\log 3<7/4<g_*$.

\section{Eight supporting lines}\label{lines}
\subsection{The five lines at higher density}
Write $h=h_B$ and $y=x_B$ in the minimum split.
For $s\ge5$, $S_P(4)<2/3$. This holds at five by the preceding
count and propagates by~\eqref{scores} since
$2S_P(4)=S_A(4)+p_A+S_B(3)$, $p_A\le1/3$ and $S_B(3)\le1/3$.
It follows for $s\ge6$ that
\begin{equation}\label{corner}
 S_P(3.2)<5/12,\qquad
 S_P(4)+\min(1/30,5/16-p_P)<2/3 .
\end{equation}
For the first use $S_A(4.2)<11/15$ and~\eqref{tenth}.
For the second, by~\eqref{single} either $S_B(3)\le h-y$
or $S_B(2)\le(h-1/4)/2$, according as $\phi(y)\ge4y$ or
$\phi(y)\ge y+1/4$. In the former case
$3y\ge 2p_A+h-4/5$ by~\eqref{cross}--\eqref{inside} and
$(1-3h)(4/5-2p_A)\ge0$. Thus $p_A+h-y\le3/5$.
In the latter case $2S_P(3)<2/3+1/24$.
These prove the respective alternatives in~\eqref{corner}.

For $s\ge7$ we claim
\begin{equation}\label{middle}
 S_P(3.1)\le.389,\quad S_P(3)\le109/300,\quad
 S_P(2.8)\le.3151 .
\end{equation}
If either of the first two fails, use~\eqref{scores} with the
corresponding $L$, claimed cap $q$ and upper-face cap $d$
from~\eqref{tenth}. Then
$p_A>(2q-d-5/12)/(L-2.2)$, so $x_A\ge2p_A-7/15>.12$.
Use P21 with $S_A(4.1)<.7$ or A20 with $S_A(4)<2/3$ respectively,
a contradiction.

For the third suppose it fails and put $r=S_A(3.8)$. A18 gives
$r>.5797$. Make a second minimum split, this time of $A$ into
$C,D'$. Write $h'=h_{D'}$ and $y'=x_{D'}$. Interpolation gives
\[
 2r=S_C(4.8)+S_{D'}(2.8),\quad
 S_C(4.8)<14/15,\quad S_{D'}(2.8)\le.75h'+.025\le.275 .
\]
The lower bound $S_C(4.8)>.8844$ excludes dimension five, where
the upper bound is $(21+.8\cdot9)/32$. Hence~\eqref{corner} yields
\[
 x_C>2(2r-.275-5/12)/1.6-7/15,\qquad
 .75h'+.025\ge S_{D'}(2.8)>2r-14/15 .
\]
Successive applications give the following strict lower bounds.
\[
\begin{array}{cccccl}
 r&x_C&h'& y' & x_A &\text{rules for } D',B\\\hline
 .5797 & .118 & .268 & .21 & .12 & \text{Y28, B18}\\
 .5937 & .15 & .305 & .24 & .14 & \text{Z28, C18}
\end{array}
\]
Indeed Y28 then Z28 force the fourth column, and
$2x_A\ge y'+h'x_C$ gives the fifth. Then $y\ge hx_A$ permits B18
and C18 respectively, increasing the bound on $r$ first to $.5937$
and then to $.6042$. Yet $r<29/48$ by interpolation at $3.2,4$.
This proves~\eqref{middle}.

\subsection{Three lines using classes of size two}
Continue with $s\ge7$ and the two minimum splits. Write
$x=x_C$, $h=h_{D'}$, $y=x_{D'}$, $a'=x_A$, $z=t_2(A)$.
Lemma~\ref{classes} and~\eqref{cross} give
\begin{equation}\label{gates}
 hx\le y\le h\le1/3,\quad 2a'\ge hx+y,\quad 2z\ge x+y,\quad
 x_B\ge a'h_B,\quad t_2(B)\ge zh_B .
\end{equation}
By~\eqref{inside} we have $p_C\le\min(1/3,7/30+x/2)$. Therefore
for $L\ge2$,
\begin{align}
 S_C(L+2)&<L/3-\delta_L(x),\label{loss}\\
 \delta_L(x)&=\max(0,\min(1/30,19/240-x/2))+(L-2)(1/10-x/2)_+ .\notag
\end{align}
For dimension at least six use~\eqref{corner} at $4$.
On five points $32S_C(4)\le20$ for at most eight rows.
At nine, $32S_C(4)\le21$ and $x\ge5/32$ suffice.

The next table gives bounds of the form
\begin{equation}\label{twosplit}
 S_{D'}(L)+2S_B(L-1)\le r+\delta_L(x),\qquad
 S_P(L)<(L/3+r)/4=Q .
\end{equation}
The second follows by adding~\eqref{loss} to the first and using
\eqref{scores} twice.
\[
\begin{array}{cccc}
 L&r&Q&\text{boxes checked}\\\hline
 2.6&.232&103/375&123\\
 2.4&19/120&23/96&141\\
 2.17&73/800&391/1920&210
\end{array}
\]
Here is the complete subdivision for the first inequality.
Take the B and D rules of the final 33 entries of Appendix~\ref{tables}
at $u=L-1$ and $u=L$ respectively, with the extensions in Section~\ref{local}.
Supplement the D rules at $2.4,2.6$ by $(7L-13)/24$, interpolating
between $.1$ at $2.2$ and $1/3$ at 3.
For B use $.0276$ at $1.4$ from Q5 and P, and $.03684$ at $1.6$
from P and A18. At $a'\ge.11$ also use $.0255$ at $1.6$ from H3x
and A18.

Split $[0,1/3]^2$ for $(h,y)$ at the respective D upper thresholds.
For each rectangle $[h_0,h_1]\times[y_0,y_1]$ with
$y_0\le h_1$, put $l'=\max(h_0,y_0)$ and $Y(x)=\max(y_0,l'x)$.
A B rule with lower thresholds $i,j$ on $a',z$ is available if
$2i\le l'x+Y(x)$ and $2j\le x+Y(x)$. Subdivide $[0,1/3]$ in $x$
at D lower thresholds $\alpha$ and at
\[
 (2i-y_0)/l',\quad i/l',\quad 2j-y_0,\quad 2j/(1+l')
\]
for every B rule, ignoring zero denominators and exterior cuts.
For each $[x_0,x_1]$ use the least applicable B cap $b_0$ at $x_0$
and D cap $d_0$ at $h_1,y_1$ with $\alpha\le x_0$.
By~\eqref{gates} they hold throughout. Indeed each D rule has
$\eta=\alpha$, so $t_2(D')\ge x_{D'}=y\ge hx\ge h\alpha$.
The minimum of
$r+\delta_L(x_1)-2b_0-d_0$ is zero for each line, as checked by
\src{average/check_refinement.py}{the rational subdivision}.
For example, with $L=2.17$, $.2\le h\le.23$, D17v and B17a give
$.057+2(.0198)=.0966$, covered by the loss if $x\le.155$.
Otherwise $a'\ge.031$ and $z\ge.093$ allow B17t, reducing the sum to $.083$.

At $L=2.4$ the 106 boxes with $y_1\le.22$ have minimum slack $1/1875$,
allowing $r=79/500$ there. For $y\ge.22$ we have $a'\ge.11$ and
B40n applies. This proves the crucial alternative
\begin{equation}\label{either}
 S_B(1.4)\le0\qquad\text{or}\qquad S_P(2.4)<479/2000 .
\end{equation}

\section{The sparse increment}\label{sparse}
Return to a single minimum split into $A,B$. Set $h=h_B$,
$T=2w(B)-nb$, and
$\Delta=E(P)-E(A)=2(w(B)+b)-J(a+b)+J(a)$.
\begin{proposition}\label{tail}
If $R\ge7.8$, then $\Delta\ge3.545 b$. When $a\le9b/4$
we may replace $3.545$ by $3.87$.
\end{proposition}
\begin{proof}
Assume $b>0$, since otherwise $\Delta=0$. We will use the following
bounds from Appendix~\ref{transfer}. For each class of size $j$ in
$\uparrow B$, counted once per class, put $o(j)=2F(j)/j$, where $F(j)$
is the total binary digit sum below $j$. Put $O=\sum o(j)$.
For $q>0$ with $qh\le b$ we have $O\le b(n-\log q)$.

\paragraph{Small shadows.}
If $h\le1/6$, put $q=m$ for $a\le5b$, and $q=a$ otherwise.
Then $qh\le b$ by Lemma~\ref{image}. We have
\[
 J(m)-J(a)\le b(\log q+8/5).
\]
Indeed for $a\le5b$ use
$J(m)-J(a)=b\log m+a\log(1+b/a)$ and monotonicity of the second
term, extended by zero at zero. For $a\ge5b$ use the chord of $J$
from $a$ to $6a/5$. Both work since $6\log(6/5)<8/5$.
At $h\le1/11$, $\phi(z)\ge15z/4$ up to $h$, so
$T\ge15b/4-O$ by Lemma~\ref{cost}. This gives $\Delta>4b$.

For $1/11\le h\le1/6$, $R\ge64$, choose $k\ge5$ with
$2^k\le N/q<2^{k+1}$. By Lemma~\ref{payment} with entry rate $3/8$,
\[
 T\ge\sum_j H(vj,o(j)),\qquad
 H(t,o)=3\min(1,t)-(1-\tfrac38\min(1,(2-t)_+))o \quad(v\ge0).
\]
Indeed $\phi(z)\ge3z$ up to $h$, and $\phi(z)\ge3z/8$ up to $1-h$
by symmetry and the corner bound of Lemma~\ref{charts}.
Put $t=j/2^k$. Average $H(rt,o(j))$ over
$r=8,4,2,1,1/2$ with respective weights $6,16,22,28,28$ divided
by 100. Then
\[
 \Ex_r H(rt,o(j))+k-1+t\ge 18/5 .
\]
To check this, use $o(j)\le k+d-1+t/2^d$ on $[2^d,2^{d+1}]$
for $d=-5,\ldots,1$ by~\eqref{digit}, extending the first piece to zero.
After substitution the coefficient of $k$ is nonnegative and each
piece is concave in $t$. At $k=5$ the left side minus 3 has values
\[
 \begin{array}{c|ccccccccc}
 t&0&1/32&1/16&1/8&1/4&1/2&1&2&4\\\hline
 &13/8&1947/1600&647/800&247/400&49/80&31/50&63/100&63/100&1
 \end{array}
\]
and beyond four the last substitution gives $t/2-1$.
Sum over classes using $\sum j=Nh$. The logarithmic chord gives
$k-1+N/(q2^k)\le\log(N/q)$, so
$T\ge b(18/5-n+\log q)$ and $\Delta\ge4b$.

\paragraph{Large shadows far out.}
For $h\ge1/6$, $R\ge128$, take $q=\max(a,3b)$, giving $qh\le b$
and $m/q\le4/3$. The entry rate $3/5$ works by
$\phi(z)\ge1/2$ on $[1/6,1/3]$ and symmetry for $z\ge2/3$ up to $5/6$.
Lemma~\ref{payment} at height zero gives $T\ge-2O/5$.
Since $J(m)-J(a)\le b(\log m+1/\ln2)$,
\[
 \Delta/b\ge2+.6(n-\log m)-.4\log(4/3)-1/\ln2>3.87
\]
using $n-\log m\ge6$, $\ln2>2/3$ and $\log(4/3)<1/2$.

\paragraph{The bounded range.}
Here $a/b\le1/h\le11$, and $R\le128$, reduced to $64$ if $a/b>6$.
Use consecutive intervals $[x,y]$ with endpoints
\[
 0,\ 2.4,\ 3.4,\ 3.8,\ 4,\ 4.1,\ 4.25,\ 4.5,\ 5,\ 6,\ 7,\ 8,\ 8.5,\ 9.25,\ 10,\ 11
\]
for $a/b$ (assign 6 to the preceding interval). For the stronger
claim use instead $[0,9/4]$. Take the least cap $d$ at $u$ in
Appendix~\ref{tables} using only $h\le1/\max(3,x)$.
By $T\ge ub-dN$, $N/b=(1+a/b)R/2$ and monotonicity,
\[
 \Delta/b\ge1+\log R+u-y\log(1+1/y)-d(1+y)R/2 .
\]
The right side is concave in $R$. At both endpoints the following
lower bounds result, using $64$ in place of $128$ for $x\ge6$.
\[
 \begin{array}{cccc}
 R&u&\text{all intervals}& [0,9/4]\\\hline
 {[7.8,22]}&1.5&3.546&3.889\\
 {[22,42]}&1&4.010&4.622\\
 {[42,128]}&0&4.003&4.734
 \end{array}
\]
For reproducibility replace $\log R$ by
$L(R)=2^{-14}\lfloor\log\lfloor R^{16384}\rfloor\rfloor$
and the other logarithm by $L(1+1/y)+2^{-14}$.
These are integer power and bit length tests. This proves both claims.
\end{proof}

\section{The defect and the two contact densities}
We prove~\eqref{budget} by induction on $s$. It also implies strict
positivity of $D(P)$ and hence the lower bound in Theorem~\ref{sharp}.
Since $(16/5)^{87}<2^{146}$,
$\starc+1/5800\le709/200$. Whenever $D(P)\ge m/5800$ take
$V=\ep$, since the left side is at most $m+5/16<6000m/5800$.
This covers $s=6$ and $10\le m\le12$ by~\eqref{counts}, with
smaller dimensions impossible.

For $s\ge7$, $m\ge13$, first take $R\ge7.8$. If $a\ge10$,
Proposition~\ref{tail} gives $D(P)\ge D(A)+b/5800$.
The inductive $V$ for $A$ still works, as its restricted count
is unchanged and the left side increases by $b$.
Otherwise $a/b\le9/4$. For $a\le4$ we have $E(A)\ge4(a-1)$
by checking $a=0,1,2,3,4$ with the minimum nonempty size three
and a top of size at least four for $a\ge3$.
For $5\le a\le9$, $E(A)\ge8a-12-J(a)$. Thus
\[
 E(P)\ge E(A)+3.87b>3.545(a+b).
\]
It suffices to take $b=13-a$ and check $a=0,4,5,9$ by concavity,
using $\log5\le7/3$ and $\log9\le3.17$.

For $3\le R\le7.8$ let $B_L=M(Q-S_P(L))\ge0$ with the caps below.
By~\eqref{scores},
\[
 D(P)=B_L+m(\log R+L-QR-\starc).
\]
The last column bounds the parenthesis from below. A dash means that
$\log R+L-QR\ge709/200$, already sufficient.
\[
\begin{array}{cccc}
 R& L&Q&\text{lower bound}\\\hline
 {[3,3.2]}&4&2/3&(3.2-R)/3000\\
 {[3.2,3.7]}&3.2&5/12&(R-3.2)/3000\\
 {[3.7,3.9]}&3.1&.389&\text{---}\\
 {[3.9,4.15]}&3&109/300&\text{---}\\
 {[4.15,5]}&2.8&.3151&\text{---}\\
 {[5,5.7]}&2.6&103/375&\text{---}\\
 {[5.7,6.4]}&2.4&23/96&(6.4-R)/5000\\
 {[6.4,6.5]}&2.17&391/1920&.018(R-6.4)\\
 {[6.5,7.8]}&2.17&391/1920&\text{---}
\end{array}
\]
Concavity reduces this to endpoints. At $3.2,6.4$ use exact logarithms
to give equality on both incident lines. At the remaining endpoints
in order, lower bounds for the logs are
$19/12,100/53,53/27,232/113,65/28,118/47,640/237,649/219$
by integer powers. For $R\le3.7$ take $V=S$, since the cost is
$(5/16)|M-3.2m|$ and $B_L>0$.

It remains to handle $5.7\le R\le6.5$. Put $x=M-6.4m$ and
$H=B_{2.4}>0$. Then $B_{2.17}=H-23x/640>0$.
For $x\le0$ the defect is at least $H-x/5000$.
For $x\ge0$ it is at least $H-23x/640+.018x$ and at least $.018x$.
Thus $-x\le5000D(P)$ and $H\le3D(P)$.
If $S_P(2.4)<479/2000$, then $H>M/12000$. For $x\le0$
use $D(P)\ge H>5.7m/12000$, and otherwise
$D(P)\ge H/3>6.4m/36000$. Both exceed $m/5800$.

In the other branch of~\eqref{either}, $S_B(1.4)\le0$.
Applying~\eqref{scores} and~\eqref{corner} to $A$ gives
\[
 H>23M/96-5M/24-.2(m-b)=b/5+x/32 .
\]
Take $V$ to be the ground of $A$. The required cost is
\[
 b+|b+5x/32|=\max(-5x/32,2b+5x/32)
 <10H-5x/32<6000D(P).
\]
This completes the induction. For $k=s-|V|$, the triangle inequality
in~\eqref{budget} gives
\[
 |m/M-5/(16\cdot2^k)|<12000(m/M)(G(P)-g_*) .
\]
The listed positive densities accumulate only at zero, proving
necessity in Theorem~\ref{limits}.

\section{Families approaching the bound}\label{models}
Write $T(F)=2w(F)-n|F|$ on $n$ bits. A final segment in binary
order is increasing. Starting from no rows on zero bits, add two
high bits at a time, requiring the higher and either the lower or an
old selected row. A final segment of size $c$ on a cube of size $L$
becomes a final segment of size $L+c$, and $T$ grows by $2L$.
Thus on an even number of bits the final segment of size
$(2^n-1)/3$ has $T=2|F|$.

Take even $t\ge6$, $H=2^t$, two blocks of $t$ bits called base
and extension, their union $W$, and four other bits $x,u,j,i$.
Thus $s=2t+4$. Let $Q$ be the final segment of size $(H-1)/3$
on the base and $D_0$ the final segment of size $(H^2-1)/3$ on $W$.
Specify the faces at $i$ as follows.
\begin{itemize}
\item Below, require $u$, some extension bit, and either $x$ or a
base in $Q$. Leave $j$ free.
\item Above, require $x$. Allow every choice when $u$ is present.
When $u$ is absent, require a row on $W$ in $D_0$ if $j$ is absent,
or in a final segment $E_0\subseteq D_0$ if $j$ is present.
\end{itemize}
The lower face is increasing. In the upper face any union with $u$
is allowed, and the other unions stay in the required final segment
by monotonicity. Cross unions contain $x,u$ and belong to the upper
face. Replacing $E_0$ by $D_0$ gives the shadow of the stripped
upper face, of size $(8H^2-2)/3$ in the cube of size $8H^2$.
Delete $i$, then $j$, then all extension bits, each time keeping
only the internal rows. At $j$ the stripped upper shadow has density
$(4H-1)(H-1)/(12H^2)$, and at each extension bit $(4H-1)/(12H)$.
These are below $1/3$, and no rows remain thereafter. The first
deleted bit on any subground therefore witnesses~\eqref{condition},
as in the nine-row example.

Start with $E_0=\ep$. Direct product counting gives
\[
\begin{aligned}
 3a&=8H^2-10H+2,&3T(A)&=6a+2t(4H-1),\\
 3b&=7H^2-1,&3T(B)&=13H^2-1 .
\end{aligned}
\]
Indeed the base with $x,u$ follows the two-bit rule, the nonempty
extension factor has $T=t$, and $j$ is free. Above, the part with
$u$ contributes $4H^2$ to $T(B)$, the other part $|D_0|$.
Using $T(P)=T(A)+T(B)+b-a$ gives
$3T(P)=28H^2-10H+2t(4H-1)$.
Now enlarge $E_0$ to size $(10H-1)/3$, possible since $H\ge64$.
Each added row changes $T(P)$ by at most $s$ in absolute value.
For the resulting family
\[
 m=5H^2,\quad m/2^s=5/16,\quad
 G(P)=\tfrac12(T(P)/m+\log(16/5))=g_*+O(t/2^t).
\]
This proves sharpness for every fixed cutoff. The family has the
full row and lacks the empty row. In fact $u$ is abundant since
$a>m/2$.

Adjoin one new point and only one new row, the enlarged ground.
This preserves union closure and~\eqref{condition} by using the new
bit first, its stripped shadow consisting of one point. It changes
$(s,m,w)$ to $(s+1,m+1,w+s+1)$. After $k$ steps the density is
$(m+k)/2^{s+k}$ and the change in the gap has absolute value at most
$k(s+k)/m+\tfrac12\log(1+k/m)$. Fixed $k$ gives each positive
limit, and $k=t$ gives zero. This finishes Theorems~\ref{sharp}
and~\ref{limits}.

\section{Verification and provenance}\label{checks}
The \tree{} of \href{https://github.com/shenhuang343/frankl}{the research repository}
is pinned to revision\par
\noindent\href{https://github.com/shenhuang343/frankl/commit/\rev}{\texttt{\small\rev}}.
The project notes on the \src{average/refinement.md}{sharp gap},
\src{average/concentration.md}{concentration}, \src{average/profile.md}{examples}
and \src{layers/README.md}{delayed transfer} contain the underlying arguments.

\paragraph{Lean scope.}
In \sid{BlockCharts}, \texttt{Frankl.SmallBlocks.Data} assumes 90
local estimates. Under these assumptions, \sid{SharpGlobal}
proves \texttt{internal}, \texttt{internal\_infimum} and
\texttt{unattained}. Its integer version is
$(16m)^{15m}2^{28m}<5^{15m}2^{30w}$.
In \texttt{Frankl.MeanStability}, see \sid{MeanConcentration} for
\texttt{stability} and \sid{MeanModels} for \texttt{classification}
and \texttt{active\_classification}. The formal approximation condition
uses arbitrarily large counts and an upper tolerance for the gap,
equivalent here to convergence along a sequence by the lower bound.
The nine-row obstruction and the constructions for one-sided
approximation have no local assumptions.
The two-class projection in \sid{ClassRefinement} also has none.
The formal argument uses a signed bound in the short lower-face case
and seventeen cases in \sid{BlockAssembly}. Our direct estimate when $a\le9$
 and the 474 boxes give alternative checks.
See the \src{formal/README.md}{build instructions} and
\src{formal/Audit.lean}{statement list}.

\paragraph{External checks.}
The derivation and verification of the numerical certificates for
the local inequalities remain external to Lean. Two implementations
share the mathematical reduction and the witness trees.
One uses outward rounding and forward maxima, the other exact fractions
and backward maxima. To reproduce them and compare supplementary checks
with the archived outputs, run in Bash at the revision root with
Python 3.10 or later.
\begin{verbatim}
set -eo pipefail
for f in check_mean projected projected_exact check_specs \
         check_quarter check_signs check_pairs check_endpoints \
         check_refinement check_concentration check_models
do
    python3 -IBS average/"$f".py | diff -u average/"$f".txt -
done
\end{verbatim}
The endpoint script also checks an extra rule P11, unnecessary here
by~\eqref{tenth}. The \src{average/verification.md}{verification guide}
includes a separate low-dimensional enumeration.
OpenAI Codex developed the arguments and generated most of the text,
code and formal proofs in this project. Human understanding and checks
are partial. There has been no independent human peer review.

\appendix
\section{Boundary estimates and omissions}\label{transfer}
Orient cube edges toward their larger endpoint. Write $\partial H$
for the number of edges with exactly one endpoint in $H$, divided by
the size of the ambient cube. Let
$F(j)=\sum_{i=0}^{j-1}\operatorname{popcount}(i)$.
The binary edge theorem~\cite{harper,hart} gives at most $F(j)$
edges within $j$ points, with equality for a binary initial segment.
For completeness, $F(2u)=2F(u)+u$ and
$F(2u+1)=F(u)+F(u+1)+u$ imply
\[
 F(a+b)\ge F(a)+F(b)+\min(a,b).
\]
Induct on the sum. For two even arguments halve them, for
$2u,2v+1$ use $(u,v),(u,v+1)$, and for two odd arguments
use $(u+1,v),(u,v+1)$ with the extra unit from parity.
The edge bound follows by splitting into faces of sizes $a,b$,
since at most $\min(a,b)$ edges cross between them.
Deleting any one bit set to one stays in the binary initial segment.
Hence the minimum boundary at $z=j/2^n$ is
$\phi(z)=(nj-2F(j))/2^n$. Symmetry and the half-cube recursion give
\[
 \phi(z)=\phi(1-z),\qquad
 \phi(z)=z+\phi(2z)/2\quad (z\le1/2).
\]
In particular $\phi(z)\ge z$ up to $2/3$ and $\phi(z)\ge2z$
up to $1/3$. Induct simultaneously on the dyadic denominator,
using $1-z+\phi(2z-1)/2$ above $1/2$ and doubling below.
Doubling again gives $\phi(z)\ge3z$ up to $1/6$.
On $[1/6,1/4]$ use $\phi(2z)\ge1-2z$, giving $\phi(z)\ge1/2$,
also valid through $1/3$. For $z\le1/4$,
$\phi(z)=2z+\phi(4z)/4$, with $\phi(4z)\ge8z$ up to $1/12$
and $\phi(4z)\ge1-4z$ thereafter. For $z\ge1/4$ through $1/3$
use $2z\ge z+1/4$. This proves the corner bound in Lemma~\ref{charts}.

The recurrence also gives $\phi(z)\ge2z(1-z)$ by induction and
symmetry. For $j\ge1$ and integers $k\ge0$,
\begin{equation}\label{digit}
 o(j)=2F(j)/j\le\min(\log j,k-1+j/2^k).
\end{equation}
The logarithmic inequality follows by splitting and concavity of
binary entropy, which is at least $2\min(p,1-p)$ at $p=a/(a+b)$.
For $j\le2^k$ the quadratic boundary bound in dimension $k$
gives $o(j)\le k-2+2j/2^k$. For $2^r\le j\le2^{r+1}$
with $r\ge k$ it gives $o(j)\le r-1+j/2^r$ in dimension $r+1$.
Decreasing $r$ to $k$ only increases the latter bound.

\subsection{The cost of a class}
For $B$ union-closed on $V$, complement its rows to get an
intersection-closed family $\C$. On $K=\downarrow\C$ let $X(y)$
be the intersection of the rows of $\C$ containing $y$.
Write $O(y)=X(y)\setminus y$ and $j(y)$ for the number of points with
the same closure. Set $v(y)=1/j(y)$ and extend $v,|O|$ by zero
and $j$ by infinity outside $K$. These classes are just the complements
of the previous ones. For closures $X\subseteq Z$, adjoining
$Z\setminus X$ injects generators of $X$ into generators of $Z$
by monotonicity of closure, with inverse intersection with $X$.
Thus $v$ is decreasing.
For any decreasing function $f$, put
$\mathcal D(f)=\sum_y(n-2|y|)f(y)$, the sum of its drops along edges
by collecting coefficients. Replacing each generator by its closure
and using unit mass in each class gives
\begin{equation}\label{identity}
 T=2w(B)-nb=\mathcal D(v)-2\sum_y v(y)|O(y)|.
\end{equation}
Every omission gives an internal edge of the class since adding it
preserves closure, and every internal edge is counted this way.

\begin{lemma}\label{cost}
If $\phi(z)\ge\beta z$ up to $h=|K|/N$, then $T\ge\beta b-O$,
where $O=\sum_j o(j)$ sums once per class. Also
$O\le(k-1)b+Nh/2^k$, and $O\le b(n-\log q)$ if $q>0$, $qh\le b$.
\end{lemma}
\begin{proof}
Integrating boundaries of the positive levels of $v$ gives
$\mathcal D(v)\ge\beta b$. The omission term is at most $O$ by the
edge bound. Apply~\eqref{digit} and Jensen using $\sum j=Nh$.
\end{proof}
For $h\le1/64$, $x_B\ge.04h$ we have $Nh\le25b$.
Use $\beta=6$ by the logarithmic edge bound and $k=4$ to obtain
$T\ge(3-25/16)b\ge1.4b$. This justifies extending B17n and B40n.
In general for $h\le1/3$ take $\beta=2$ and note $O\le N(h-y)/2$
with $y=x_B$, by~\eqref{digit} at $k=1$ and $o(1)=0$.
Above height $1/2$ exactly the singleton classes remain, so
\[
 T/N\ge2p_B-y+\phi(y)/2-(h-y)/2 .
\]
Using $2p_B\le h+y$ proves~\eqref{single}--\eqref{extra}.

\subsection{Transfer along edges}
Suppose $A\vee B\subseteq B$. For each $i$, on its absent face let
$E_i$ be the increasing event that no row of $A\cup B$ containing $i$
is disjoint from $y$. On $K$ in that face it means $i\in O(y)$,
since $V\setminus X(y)$ is the union of the $B$-rows disjoint from $y$,
and a disjoint $A$-row can be adjoined to any such row by union.
The density of $E_i$ in its face is $1-2|U_i(A\cup B,V)|/N$,
at most $1-h$ under~\eqref{controls}.
Choose $0\le\gamma\le1$ with $\phi(z)\ge\gamma z$ up to each such
density.

For a nonnegative function supported in an increasing event $E_i$,
the sum of its positive edge increments is at least $\gamma$ times
its sum. Indeed minimize the number of entering edges of
$H\subseteq E_i$ minus $\gamma|H|$, breaking ties by largest size.
If some faces $L,U$ satisfy $L\not\subseteq U$, use the replacements
$(L,L\cup U)$ and $(L\cap U,U)$. Both are admissible, each has the
same number of entering edges across the split, and the total of
their two sizes equals twice the original size. In other directions
the entering edge count is submodular, as checked edge by edge.
Both replacements must minimize, contradicting the tie break.
The minimizer is increasing, so all its boundary enters it.
Integrate over levels to get the function assertion.

\begin{lemma}\label{payment}
For $t\ge0$ and $\tau(r)=\min(1,(2-r)_+)$,
\[
 T\ge \mathcal D(\min(v,t))-\sum_j (1-\gamma\tau(tj))o(j).
\]
\end{lemma}
\begin{proof}
Consider the drop of $(v-t)_+$ along an edge adding bit $i$.
Ignore edges leaving $K$ and edges within one class. Group the others
by destination closure $Z$, then source closure $X$.
Necessarily $i\notin X$ and $Z$ is the closure of $X\cup\{i\}$. Every generator of $X$ gives such an edge.
Write $j,k$ for the two class sizes, $u=j/k$, $r=tk$ and
$f=|Z\setminus(X\cup\{i\})|$. The drop summed over this group is
\[
 L=(1-ru)_+-u(1-r)_+ .
\]
At fixed $Z,i$, the ratios sum to at most one by disjoint upper
endpoints. In each group $2^fu\le1$, since adding $i$ and any subset
of the $f$ extra bits generates $Z$. If $Z\setminus\{i\}\notin\C$,
adjoining all extras without $i$ gives a further $j$ generators of $Z$,
so $(2^f+1)u\le1$. Otherwise there is a direct group with $f=0$.

We claim $\sum L\ge\sum 2fu\tau(r)$ for this destination.
Without a direct group $2fu\le1-u$, and for $f\ge1$,
$u\le1/2$ gives $1-ru\ge(2-r)(1-u)$ on $[1,2]$.
The other ranges are immediate. With a direct group and $d\ge2$
groups, $\sum L\ge\max(0,d-\max(1,r))\ge(d-1)\tau(r)$,
sufficient since $2fu\le1$. A lone direct group has zero demand.

On each edge the $f$ extra bits are exactly the omissions gained.
Apply the positive increment estimate to $v\tau(tj)\ind_{E_l}$
on the absent face of each bit $l$, defining the product as zero
off $K$. The weight is decreasing, so positive increments are upper
weights on entrances. Summed over $l$ and all edge groups, twice
their sum is the demand just bounded. Hence the drop pays at least
$2\gamma\sum_y v(y)\tau(tj(y))|O(y)|$.
Subtract the remaining omissions in~\eqref{identity} using their class
bounds. The two parts of $v$ have additive drops, proving the result.
\end{proof}

This also proves necessity of~\eqref{condition} for a strict Frankl
counterexample. If it fails on $V$, group rows by their part outside
$V$. Within each nonempty group the traces $B$ are union-closed
and stable under the internal rows $A=P\cap2^V$. Each $E_i$ has
density at most $2/3$. Taking $\gamma=1,t=0$ gives $T\ge0$ in
each group. Summing forces some point in $V$ to occur in at least
half the rows.

\section{From the boundary to a rational certificate}\label{cert}
\subsection{Counting missing exits}
For a downset $H$ of density $z$ in a cube of size $N$, write $e(y)$
for the number of immediate supersets outside $H$ of $y\in H$.
For $m=0,1,2$, let $G_m(z)=2\sum_{i=1}^m(z-2^{-i})_+$. Then
\begin{equation}\label{exit}
 \partial H\ge \phi(z)-G_m(z)+N^{-1}\sum_{y\in H}(m-e(y))_+ .
\end{equation}
To prove this let $U(H)$ be $F(|H|)$ minus the number of internal
edges, $g_m(N,a)=NG_m(a/N)$ and $L_m(H)$ the unnormalized last sum.
We need $L_m(H)\le2U(H)+g_m(N,|H|)$, immediate at $m=0$ or
dimension zero. Induct simultaneously. For nested faces $B\subseteq A$
of sizes $b\le a$ on a cube of size $N'$,
\[
 U(H)=U(A)+U(B)+\Delta,\qquad
 \Delta=F(a+b)-F(a)-F(b)-b\ge0,
\]
\[
 L_m(H)\le\min(L_m(A),L_{m-1}(A)+b)+L_m(B)
\]
since $A\setminus B$ gains an exit. Substitution of the inductive
estimates and cancellation reduces the claim to
\[
 \sum_{r=M',2M',\ldots,N'/2}\min((a-r)_+,(r-b)_+)
 \le\Delta+(a-M'-b/2)_+,\qquad M'=N'/2^m ,
\]
where $r$ doubles. Indeed each term is
$(a-r)_++(b-r)_+-(a+b-2r)_+$.
For $a\le M'$ this is clear. If $a\ge2M'$ each summand is
at most $(a-r)_+-(a-2r)_+$. For $b\le2M'$ the first saves
$\min(M',b)\ge b/2$ and the bounds telescope. For $b>2M'$ start
at the first $r>b$ if any, giving at most $(a-r)_+$.

In the remaining case $M'<a<2M'$, $M'$ is an integral power of two.
Assume $b<M'$ and set $s'=a-M'$. Only $\min(s',M'-b)$ remains.
If $s'+b\le M'$ use $F(M'+q)=F(M')+q+F(q)$ for $q\le M'$
to get $\Delta\ge\min(s',b)$, sufficient with $(s'-b/2)_+$.
Otherwise replace $(a,b)$ by $(2M'-b,2M'-a)$. This preserves $\Delta$
by the binary identity $F(2M'-q)=F(2M')+F(q)-q\log(2M')$
applied also at $4M'$ for the sum. The preceding case gives
$\Delta\ge\min(M'-s',M'-b)$, sufficient after adding
$(s'-b)_+$. This proves~\eqref{exit}.

\subsection{Reserving drop only on crossed levels}
Return to the classes of Appendix~\ref{transfer}. Set
$H_r=\{j(y)\le r\}$, $z_r=t_r(B)$, $z_0=0$, $x_j=z_j-z_{j-1}$,
$p_r=1/(r(r+1))$. Fix integers $\ell\ge1$, $t\ge\ell$, also
allowing $t=\infty$. Then
$\min(v,1/\ell)=\sum_{r\ge\ell}p_r\ind_{H_r}$.
In~\eqref{exit} use $m_r=2$ for $\ell\le r<t$ and $m_r=1$ thereafter.
From the drop of $(v-1/\ell)_+$ on an edge exiting $H_r$ at a
point in class size $j$, reserve
\[
 b_j=\min(1/\ell,(1/j-1/\ell)_+),\qquad
 a_{jr}=\min(b_j,1/r)-\min(b_j,1/(r+1)),
\]
where the amount reserved is $a_{jr}$. If the upper size is $k$,
the total reservation is $(b_j-1/k)_+$ by telescoping.
It fits in the drop since a positive reservation requires $j<\ell<k$.
As $0\le a_{jr}\le p_r$,
$a_{jr} e+p_r(m_r-e)_+\ge m_r a_{jr}$.
Thus the reserved amount and last term of~\eqref{exit} together
contribute at least $b_j+(b_j-1/t)_+$ per generator across all levels.

We need the remaining drop for the transfer. In the notation of
Lemma~\ref{payment}, now $r=k/\ell$. For each group the remainder is
\[
 D(u,r)=(1-ru)_+-u(1-r)_+
          -(\min(ru,(1-ru)_+)-u)_+ .
\]
We claim $\sum D(u,r)\ge\sum 2fu\,\sigma(r)$ at each destination, with
\[
 \sigma(r)=\min\big\{1,(2-r)_+,
 (5/4-r/2+(1-3r/4)_+)_+\big\}.
\]
At $r\le1$ this follows from the previous proof. At $r\ge1$ we have
\[
 D(u,r)\ge\max(0,1-(2r-1)u,\min(u,1-ru))
\]
by bounding the reservation by $(r-1)u$ or $((1-ru)_+-u)_+$.
Only $1\le r\le2$ remains. When $3u\le1$ the second bound gives
$D\ge(1-u)(2-r)$ since the difference is $(r-1)(1-3u)$.
This suffices without a direct group, and for every $f\ge3$
since $2^f\ge2f+1$ then. With a direct group and $d\ge3$ groups,
$\sum D\ge d-2r+1\ge(d-1)(2-r)$, sufficient as before.

For two groups, let $w$ be the direct ratio and $u$ the other.
Then $D(w,r)\ge1-r+ru$. For $w\ge1/2$ use $\min(w,1-rw)$
and $w+u\le1$. Otherwise it suffices to obtain $1-r/2$,
using $1-(2r-1)w$ when $w\le1-r/2$ (the excess at the endpoint
is $(r-1)^2$) and $\min(w,1-rw)$ otherwise.
For $f=1$, $3u>1$, add $\min(u,1-ru)$ to the direct bound.
The excess over $2u(2-r)$ is the minimum of $(r-1)(3u-1)$
and $(1-2u)(2-r)$. For $f=2$, $u\le1/4$, the sum is at least
\[
 1-(2r-1)u+(1-r+ru)_+
 \ge5/4-r/2+(1-3r/4)_+\ge4u\sigma(r),
\]
using monotonicity in $u$. This proves the claim.

The entry argument applies with decreasing weight $v\sigma(j/\ell)$.
Combining the remaining omission cost, the reserved amounts and
\eqref{exit}, with $G_1=0$, $G_2(z)=2(z-1/4)_+$ on the range, gives
\begin{align}
 A_j(\ell,t)&=\frac{u+(1-\gamma\sigma(j/\ell))o(j)}j
     -\frac2{\max(j,\ell)}-b_j-(b_j-1/t)_+,\notag\\
 S_B(u)&\le\sum_{j\ge1}x_j A_j(\ell,t)
 -\sum_{r\ge\ell}p_r\big(\phi(z_r)-2z_r-\ind_{r<t}G_2(z_r)\big).
 \label{objective}
\end{align}
Here $u$ again denotes the score parameter. We used
$\sum_{r\ge\ell}p_rz_r=\sum_jx_j/\max(j,\ell)$.
All series converge by telescoping, with levels eventually constant.

\subsection{Checking a leaf}
For a shadow subinterval $[b,h]\subseteq[l,r]$ use the minorant
$\psi_0(z)=\min(2q,1-q)$, $\psi_{d+1}(z)=q+\psi_d(2q)/2$,
$q=\min(z,1-z)$. The boundary recursion proves $\psi_d\le\phi$.
Set $\gamma=\min(1,\inf_{0<z\le1-b}\psi_d(z)/z)$.
On each affine piece the ratio is monotone, so the knots and last
endpoint suffice. This rate is valid by~\eqref{controls}.
Take a weighted average over the leaf's pairs $(\ell,t)$,
writing $A_j$ for the averaged coefficient,
$C_j=p_j\Pr(\ell\le j)$ and $B_j=p_j\Pr(\ell\le j<t)$.
Retain levels through $H$. Check $\psi_d(z)\ge2z$ on $[0,h]$
and, if any $t=\infty$, also $\psi_d(z)\ge2z+G_2(z)$.
Require $t=\ell$ or $t\le H+1$ for every finite $t$.
These tests allow dropping all corrections past $H$.

For the rational check bound all $A_j$, $j>H$, by a common $M'\ge0$.
Compute through $\max(H,2\max\ell)$, then use $(u-2+o(j))/j$
through 4096 and $(u+10)/4096$ thereafter by~\eqref{digit} and
decrease of $(u-2+\log j)/j$. All leaves have $H<4096$,
$2\ell\le4096$. Put $A_{H+1}=M'$. Summation by parts reduces
the comparison with $c$ to maximizing
\[
 M'h+\sum_{j=1}^H \left((A_j-A_{j+1})z_j
      -C_j(\psi_d(z_j)-2z_j)+B_jG_2(z_j)\right).
\]
Impose $0\le z_1\le\cdots\le z_H\le h$, $\alpha b\le z_1\le\min(v,h)$
and $z_2\ge\eta b$ where present, plus the ancestor splits.
The grid contains $0,h$, all these bounds, and the knots of the
piecewise affine terms. Concretely include
$i/(6\cdot2^d)$ in range for $i\bmod6\in\{0,2,3,4\}$.
Any maximal block of equal off-grid coordinates can be moved together
in a nondecreasing direction for the objective until it meets a knot
or another block. Repetition gives a grid maximum.
If $f_j$ is summand $j$, start with $D_{H+1}(q)=0$ and compute
\[
 D_j(q)=\max_{z\ge q}\{f_j(z)+D_{j+1}(z)\}
\]
over allowed grid points, taking an empty maximum as $-\infty$.
The tests give $M'h+D_1(0)<c$ at every leaf.

Each JSON witness after its header lists successive right shadow
endpoints, depth $d$, prefix length $H$ and a tree.
An internal node $[j,k,L,U]$ splits $z_j$ at grid index $k$
(levels $j$ start at one, grid indices $k$ at zero) with the endpoint included on both sides. A leaf starts
with zero followed by triples $\ell,t,w$ with $t=0$ for infinity
and positive integer weights $w$ normalized by their sum.
The exact routines \src{layers/exact.py}{\texttt{layers/exact.py}}
and \src{average/projected_exact.py}{\texttt{average/projected\_exact.py}}
specify the grids for the respective header formats. This completes
the computational reduction of Lemma~\ref{charts}.
\clearpage
\section{The local score bounds}\label{tables}
The columns are those in~\eqref{test}, followed by the number of
leaves. The full formal input has 90 inequalities and 5,069 leaves.
We include the entire input for comparison, even where this proof
uses only a subset. File names are the rule names with suffix
\texttt{.json}. Rule P is in \texttt{layers/sections}, followed by four
rules in \texttt{average/faces}, 19 in \texttt{average/projection},
26 in \texttt{average/increments}, seven in \texttt{average/endpoints}
and 33 in \texttt{average/refinement}.
\begin{center}\small
\setlength{\tabcolsep}{10pt}
\begin{tabular}{lrrrrrrrr}
\toprule
Rule &$u$&$l$&$r$&$\alpha$&$\eta$&$v$&$c$&Leaves\\
\midrule
P & 1.5 & 0 & 1/3 & 0 & 0 & 1 & .03 & 481\\
M3a & 1.5 & 1/6 & .2 & 0 & 0 & 1 & .021 & 51\\
M3b & 1.5 & .2 & 2/9 & 0 & 0 & 1 & .0255 & 9\\
M3c & 1.5 & 2/9 & 4/17 & 0 & 0 & 1 & .0285 & 10\\
M5 & 2.5 & 0 & 1/3 & 0 & 0 & 1 & .19 & 5\\
\addlinespace[3pt]
H3x & 1.5 & 0 & 1/3 & .11 & .11 & 1 & .013 & 15\\
H5 & 2.5 & 0 & 1/3 & 0 & 0 & .22 & .158 & 14\\
Q1 & 1 & 0 & 1/3 & 0 & 0 & 1 & .018 & 95\\
Q1a & 1 & 0 & 1/3 & .017 & .017 & 1 & .0134 & 169\\
Q1b & 1 & 0 & 1/3 & .023 & .023 & 1 & .011 & 136\\
Q1c & 1 & 0 & 1/3 & .027 & .027 & 1 & .01 & 85\\
Q2 & 2 & 0 & 1/3 & 0 & 0 & 1 & .073 & 67\\
Q2a & 2 & 0 & .21 & 0 & 0 & 1 & .047 & 7\\
Q2b & 2 & 0 & .23 & 0 & 0 & 1 & .056 & 6\\
Q2c & 2 & 0 & .24 & 0 & 0 & 1 & .059 & 9\\
Q2x & 2 & 0 & 1/3 & .115 & .115 & 1 & .063 & 27\\
Q5 & 1.25 & 0 & 1/3 & 0 & 0 & 1 & .024 & 162\\
Q5a & 1.25 & 0 & 1/3 & .031 & .031 & 1 & .017 & 148\\
Q5b & 1.25 & 0 & 1/3 & .045 & .045 & 1 & .014 & 71\\
Q5x & 1.25 & 0 & 1/3 & .06 & .06 & 1 & .009 & 28\\
Q9 & 2.25 & 0 & 1/3 & 0 & 0 & 1 & .115 & 17\\
Q9a & 2.25 & 0 & .27 & 0 & 0 & 1 & .086 & 20\\
Q9b & 2.25 & 0 & .3 & 0 & 0 & 1 & .099 & 17\\
Q9y & 2.25 & 0 & 1/3 & 0 & 0 & .12 & .106 & 57\\
\addlinespace[3pt]
J00\_00 & 0 & 0 & 1/3 & 0 & 0 & 1 & .0068 & 17\\
J00\_01 & 0 & 0 & .2 & 0 & 0 & 1 & .0058 & 21\\
J00\_02 & 0 & 0 & 1/7 & 0 & 0 & 1 & .0053 & 49\\
J00\_03 & 0 & 0 & .125 & 0 & 0 & 1 & .0051 & 20\\
J00\_04 & 0 & 0 & 2/17 & 0 & 0 & 1 & .00471 & 22\\
J00\_05 & 0 & 0 & 4/37 & 0 & 0 & 1 & .00437 & 27\\
J00\_06 & 0 & 0 & .1 & 0 & 0 & 1 & .004 & 43\\
\addlinespace[3pt]
J04\_00 & 1 & 0 & 2/9 & 0 & 0 & 1 & .0163 & 22\\
J04\_01 & 1 & 0 & .2 & 0 & 0 & 1 & .01209 & 105\\
J04\_02 & 1 & 0 & 1/7 & 0 & 0 & 1 & .01068 & 27\\
J04\_03 & 1 & 0 & .125 & 0 & 0 & 1 & .0101 & 28\\
J04\_04 & 1 & 0 & 2/17 & 0 & 0 & 1 & .00931 & 14\\
J04\_05 & 1 & 0 & 4/37 & 0 & 0 & 1 & .00864 & 25\\
J04\_06 & 1 & 0 & .1 & 0 & 0 & 1 & .00793 & 35\\
\addlinespace[3pt]
J06\_00 & 1.5 & 0 & 5/19 & 0 & 0 & 1 & .0296 & 227\\
J06\_01 & 1.5 & 0 & .25 & 0 & 0 & 1 & .0294 & 88\\
J06\_02 & 1.5 & 0 & 10/41 & 0 & 0 & 1 & .0283 & 27\\
J06\_03 & 1.5 & 0 & 4/17 & 0 & 0 & 1 & .02685 & 35\\
J06\_04 & 1.5 & 0 & 2/9 & 0 & 0 & 1 & .02436 & 31\\
J06\_05 & 1.5 & 0 & .2 & 0 & 0 & 1 & .02065 & 46\\
J06\_06 & 1.5 & 0 & 1/6 & 0 & 0 & 1 & .01786 & 40\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\begin{center}\small
\setlength{\tabcolsep}{10pt}
\begin{tabular}{lrrrrrrrr}
\toprule
Rule &$u$&$l$&$r$&$\alpha$&$\eta$&$v$&$c$&Leaves\\
\midrule
J06\_07 & 1.5 & 0 & 1/7 & 0 & 0 & 1 & .0157 & 36\\
J06\_08 & 1.5 & 0 & .125 & 0 & 0 & 1 & .0148 & 18\\
J06\_09 & 1.5 & 0 & 2/17 & 0 & 0 & 1 & .0136 & 11\\
J06\_10 & 1.5 & 0 & 4/37 & 0 & 0 & 1 & .0126 & 9\\
J06\_11 & 1.5 & 0 & .1 & 0 & 0 & 1 & .01145 & 8\\
\addlinespace[3pt]
A18 & 1.8 & 0 & 1/3 & 0 & 0 & 1 & .0505 & 203\\
A20 & 2 & 0 & 1/3 & .12 & .12 & 1 & .06 & 41\\
B18 & 1.8 & 0 & 1/3 & .12 & .12 & 1 & .0365 & 20\\
C18 & 1.8 & 0 & 1/3 & .14 & .14 & 1 & .026 & 28\\
P21 & 2.1 & 0 & 1/3 & .12 & .12 & 1 & .078 & 31\\
Y28 & 2.8 & 0 & 1/3 & 0 & 0 & .21 & .2255 & 6\\
Z28 & 2.8 & 0 & 1/3 & 0 & 0 & .24 & .252 & 3\\
\addlinespace[3pt]
B17a & 1.17 & 0 & 1/3 & 0 & 0 & 1 & .0198 & 291\\
B17b & 1.17 & 0 & 1/3 & .025 & .0575 & 1 & .0165 & 57\\
B17c & 1.17 & 0 & 1/3 & .033 & .07 & 1 & .0115 & 62\\
B17d & 1.17 & 0 & 1/3 & .04 & .085 & 1 & .005 & 43\\
B17e & 1.17 & 0 & 1/3 & .043 & .095 & 1 & .002 & 55\\
B17n & 1.17 & 1/64 & 1/3 & .046 & .1 & 1 & 0 & 62\\
B17q & 1.17 & 0 & 1/3 & .036 & .075 & 1 & .0078 & 75\\
B17t & 1.17 & 0 & 1/3 & .03 & .065 & 1 & .013 & 86\\
B40n & 1.4 & 1/64 & 1/3 & .11 & .11 & 1 & 0 & 21\\
B40q & 1.4 & 0 & 1/3 & .048 & .1 & 1 & .0158 & 109\\
B40r & 1.4 & 0 & 1/3 & .055 & .11 & 1 & .0119 & 88\\
B40t & 1.4 & 0 & 1/3 & .039 & .08 & 1 & .019 & 60\\
B60l & 1.6 & 0 & 1/3 & .035 & .08 & 1 & .033 & 81\\
B60n & 1.6 & 0 & 1/3 & .078 & .135 & 1 & .026 & 34\\
B60q & 1.6 & 0 & 1/3 & .052 & .052 & 1 & .03 & 401\\
B60s & 1.6 & 0 & 1/3 & .13 & .13 & 1 & .0068 & 26\\
B60w & 1.6 & 0 & 1/3 & .125 & .17 & 1 & .0085 & 17\\
\addlinespace[3pt]
D17 & 2.17 & 0 & 1/3 & .12 & .12 & .115 & .09125 & 24\\
D17a & 2.17 & 0 & 1/3 & 0 & 0 & .115 & .094 & 58\\
D17r & 2.17 & 0 & .25 & 0 & 0 & 1 & .072 & 12\\
D17s & 2.17 & 0 & .3 & 0 & 0 & 1 & .079 & 62\\
D17t & 2.17 & 0 & .2 & 0 & 0 & 1 & .04 & 54\\
D17v & 2.17 & 0 & .23 & 0 & 0 & 1 & .057 & 12\\
D40b & 2.4 & 0 & 1/3 & 0 & 0 & .06 & .129 & 35\\
D40r & 2.4 & 0 & .24 & 0 & 0 & 1 & .079 & 14\\
D40s & 2.4 & 0 & .3 & 0 & 0 & .22 & .115 & 18\\
D40t & 2.4 & 0 & .275 & 0 & 0 & .22 & .104 & 26\\
D40v & 2.4 & 0 & .32 & 0 & 0 & .22 & .1275 & 37\\
D40y & 2.4 & 0 & 1/3 & 0 & 0 & .22 & .134 & 37\\
D60q & 2.6 & 0 & .24 & 0 & 0 & 1 & .103 & 7\\
D60s & 2.6 & 0 & .3 & 0 & 0 & .225 & .16 & 7\\
D60v & 2.6 & 0 & 1/3 & 0 & 0 & .11 & .1718 & 19\\
D60y & 2.6 & 0 & 1/3 & 0 & 0 & .225 & .18 & 10\\
\bottomrule
\end{tabular}
\end{center}

\end{document}